\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,top=25mm,bottom=25mm,left=27mm,right=27mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{154E61}
\usepackage[unicode,bookmarksopen=false,hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,pdfauthor={Zhennuo Xiang},
pdftitle={Almost transitive subspaces and Hilbert geometry}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\A}{\mathcal A}
\newcommand{\cl}{\overline}
\newcommand{\Tr}{\operatorname{Tr}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\title[Almost transitive subspaces and Hilbert geometry]{Almost transitive subspaces of Schatten classes and scattered $C^*$-algebras}
\author{Zhennuo Xiang}
\address{Central University of Finance and Economics}
\email{zhennuoxiang@gmail.com}
\date{}
\begin{document}
\begin{abstract}
Let $H$ be a real or complex Hilbert space and $1\le p<\infty$. If a closed real subspace of the Schatten class $S_p(H)$ is almost transitive in the inherited norm, it is linearly isometric to a Hilbert space. The same conclusion holds for an almost transitive real Banach space $X$ if a continuous positive quadratic map $Q$ into a scattered $C^*$-algebra satisfies $\|Q(x)\|=\|x\|^2$ for all $x\in X$. In particular, this applies to almost transitive closed real subspaces of the algebra in its operator norm. For Schatten classes we separate the contribution of a common Hilbert subspace from the contributions of its orthogonal complements in iterated ultrapowers. For scattered algebras we prove that the maximal analytic branches of a common spectral set determine a quadratic polynomial on each real line.
\end{abstract}
\maketitle
\allowdisplaybreaks[1]
\interfootnotelinepenalty=10000
\clubpenalty=9500
\widowpenalty=9500
\displaywidowpenalty=9500
\raggedbottom
\setlength{\emergencystretch}{2em}

\section{Two isometric conclusions}

Let $G$ be the group of surjective real linear isometries of a real Banach space $X$. Its norm is \emph{almost transitive} if $Gx$ is dense in the unit sphere $S_X$ for every $x\in S_X$. Mazur's rotations problem asks whether a transitive norm on a separable real Banach space must be induced by an inner product \cite{CFR}. We ask which ambient norms force this conclusion for their almost transitive subspaces. The rotations of a subspace need not extend to the ambient space.

For a real or complex Hilbert space $H$, let $S_p(H)$ consist of the compact operators $A$ for which $\|A\|_p^p=\Tr |A|^p<\infty$. The trace counts the positive singular values to the power $p$ with multiplicities.

\begin{thm}\label{sch}
Let $1\le p<\infty$. Every closed real linear subspace of $S_p(H)$ with almost transitive inherited norm is linearly isometric to a real Hilbert space.
\end{thm}

A complex $C^*$-algebra is \emph{scattered} if each of its nonzero quotients by a closed two-sided ideal contains a minimal projection \cite[Theorem 1.4]{GK}. Here a minimal projection $e$ in $B$ satisfies $e\ne0$ and $eBe=\C e$. A real quadratic map is the restriction of a real bilinear map to the diagonal.

\begin{thm}\label{sca}
Let $X$ have an almost transitive norm and let $\A$ be a scattered $C^*$-algebra. Suppose a continuous real quadratic map $Q:X\to\A$ satisfies
\[
             Q(x)\ge0,\qquad \|Q(x)\|=\|x\|^2\qquad (x\in X).
\]
Then the norm of $X$ is induced by a real inner product.
\end{thm}
\begin{cor}\label{sub}
Every closed real linear subspace of a scattered $C^*$-algebra with almost transitive inherited norm is linearly isometric to a Hilbert space. This applies to compact operators on a complex Hilbert space in the operator norm.
\end{cor}
\begin{proof}
For the inclusion $J$ take $Q(x)=(Jx)^*Jx$. The compact operators on a nonzero Hilbert space form a simple algebra containing rank-one projections. Indeed, multiplying a nonzero operator on the two sides by rank-one operators produces any desired rank-one operator. Their span is dense.
\end{proof}

Neither theorem requires separability. Both amount to proving
\begin{equation}\label{para}
       \|x+y\|^2+\|x-y\|^2=2\|x\|^2+2\|y\|^2.
\end{equation}
Real polarization then recovers the inner product, and completeness gives the Hilbert space conclusion.

\subsection*{Relation to earlier work}
Dilworth and Randrianantoanina \cite[Corollary 2.21]{DR} obtained an isomorphic Hilbert space conclusion for subspaces of $S_p(\ell_2)$, $1<p<\infty$, $p\ne2$, under a hereditary renorming hypothesis. They require every subspace to admit an equivalent convex transitive norm. Theorem~\ref{sch} assumes almost transitivity of the specified norm on $X$ alone. The conclusion concerns that very norm, including the trace norm when $p=1$.

The proof uses stability in the sense of Krivine and Maurey \cite{KM}. Stability of the Schatten classes is classical \cite{Ar,Ba}. We give a proof that also identifies the part of the trace lost in a Hilbert space ultrapower. The separation theorem \cite[Theorem~1.3]{Xi} gives a single exponent $r$ and an ultrafilter of rotations that work for every pair of vectors. The Clarkson--McCarthy inequalities \cite{Mc} and their equality case \cite[Theorem A1]{RX} suggest testing $r=p$ by disjointness. We need an estimate uniform over the dimension for approximate equality. A convex truncation gives this estimate. After excluding $r=p$ when $p\ne2$, we repeat pairs of rotated vectors. The part joining a common subspace to its orthogonal complement then determines the original squared norm.

For Theorem~\ref{sca} the object that persists under rotation is the top spectral value of a positive element. Analytic set-valued functions and the local maximum principle for spectra \cite{Sl} motivate the argument. An intersection of spectral graphs need not inherit a maximum principle. We select branches that cannot be scaled up in the intersection and prove the principle for the closure of their union. It converts the top spectral value on a short real interval into a polynomial on the whole line. This proof is independent of the separation theorem.

\section{Trace estimates and Hilbert space ultrapowers}\label{trace}

\subsection*{A real self-adjoint representation}
Fix $1\le p<\infty$. We first represent the norm in Theorem~\ref{sch} by a real linear map $J$ into self-adjoint operators on a real Hilbert space. For a real $H$ send $A$ to
\begin{equation}\label{dil}
          2^{-1/p}\begin{pmatrix}0&A^*\\ A&0\end{pmatrix}
                    \quad\text{on }H\oplus_2 H.
\end{equation}
For a complex $H$ use the real scalar product $\operatorname{Re}\langle\cdot,\cdot\rangle$ and replace $2$ in the normalization by $4$. Indeed, take orthonormal eigenvectors $v_i$ of $A^*A$ for the positive eigenvalues $\sigma_i^2$, using a basis in each eigenspace. The vectors $u_i=Av_i/\sigma_i$ are orthonormal. The orthogonal complement of the $v_i$ is $\ker A$ by the compact spectral theorem. In the complex case adjoin $\mathrm i v_i,\mathrm i u_i$ to the respective systems over $\R$. Before normalization the block operator has eigenvectors $(v_i,\pm u_i)/\sqrt2$ of eigenvalues $\pm\sigma_i$, with the additional pairs in the complex case, and vanishes on their orthogonal complement. Thus the representation preserves the $p$-norm. In what follows $H$ denotes the resulting real Hilbert space.

\subsection*{Finite tests}
For a bounded self-adjoint operator $A$ put
\begin{equation}\label{tests}
 M(A)=\sup\sum_i w_i|\langle Ax_i,x_i\rangle|^p,\qquad
 N(A)=M(A)^{1/p}.
\end{equation}
The supremum is over finite systems with $w_i\ge0$, $\|x_i\|\le1$ and
$\sum_i w_i\langle x_i,y\rangle^2\le\|y\|^2$ for all $y$. We call $M(A)$ the mass of $A$. For any compact self-adjoint $A$ with nonzero eigenvalues $\lambda_k$ and corresponding orthonormal eigenvectors $v_k$ counted with multiplicity,
\begin{equation}\label{diag}
                  M(A)=\sum_k|\lambda_k|^p.
\end{equation}
Finite subsets of the eigenvectors with weights one give the lower bound. For the upper bound apply scalar Jensen to the weights $\langle x_i,v_k\rangle^2$, adding the missing weight at zero. Sum over $i$ and use the test inequality with $y=v_k$. Infinite sums follow by finite truncation. In particular $M(Jx)=\|x\|^p$.

We record the properties needed on larger Hilbert spaces as well. On operators of finite mass, Minkowski's inequality for each test gives the triangle inequality for $N$. A single vector test and real polarization give $\|A\|_{\rm op}\le N(A)$. For a bounded linear map $j$ write $j_\#A=jAj^*$. If $j$ is a contraction, applying $j^*$ to a test gives a test, so $N(j_\#A)\le N(A)$, with equality for an isometric embedding by applying $j^*$ in reverse.

If $A,B$ are supported on orthogonal subspaces, then
\begin{equation}\label{orth}
                  M(A+B)=M(A)+M(B).
\end{equation}
Here support on a closed subspace with projection $P$ means $A=PAP$. Combine tests projected onto the two subspaces for the lower bound. For the upper bound, a test vector $x$ gives normalized components $Px/\|Px\|$ and $Qx/\|Qx\|$ for the two projections, omitting zero components. Multiply the original weight by $\|Px\|^2$ and $\|Qx\|^2$ respectively. Each projected system is admissible, and Jensen with the remaining weight at zero proves the bound.

Every self-adjoint $A$ of finite mass is approximable by finite compressions in $N$. Choose a test within $\eta>0$ of $M(A)$ and let $E$ span its vectors. Write $P$ for the projection onto $E$ and $P^\perp=I-P$. Adjoining tests on $E^\perp$ gives $M(P^\perp A P^\perp)\le\eta$. The difference $A-P^\perp A P^\perp$ is supported on $E+AE$. For every projection $R$ whose range contains $E+AE$ we obtain
\begin{equation}\label{approx}
                       N(A-RAR)\le 2\eta^{1/p}.
\end{equation}
Indeed, only $P^\perp A P^\perp$ and its compression remain in the difference. This proves compactness and permits simultaneous approximation of any finite list.

\subsection*{A strict trace estimate}
\begin{lem}\label{gap}
Suppose $p\ne2$, $\epsilon_p=\operatorname{sgn}(p-2)$ and $0<s<t$. There is $d=d(p,s,t)>0$ such that self-adjoint operators of finite mass with $\|A\|_{\rm op},\|B\|_{\rm op}\le s$ and $\|A+B\|_{\rm op}>t$ satisfy
\begin{equation}\label{gapineq}
 \epsilon_p\big(M(A+B)+M(A-B)-2M(A)-2M(B)\big)\ge d.
\end{equation}
For $p=2$ the expression inside the parentheses is always zero.
\end{lem}
\begin{proof}
First work in finite dimension. For a convex function $g$ on $[0,\infty)$ with $g(0)=0$ and $D=A^2+B^2$ we have
\begin{equation}\label{conv}
 \frac{\Tr g((A+B)^2)+\Tr g((A-B)^2)}2
       \ge\Tr g(D)\ge\Tr g(A^2)+\Tr g(B^2).
\end{equation}
Let $(c_k)$ be an orthonormal eigenbasis of $D$ with eigenvalues $\mu_k$. For the first inequality use
$\mu_k=(\|(A+B)c_k\|^2+\|(A-B)c_k\|^2)/2$ and expand each squared norm in its own eigenbasis. Scalar Jensen and summation give the assertion.

For a unit eigenvector $x$ of $A$ set
\[
 a_k=\langle c_k,Ax\rangle,\qquad
 w_k=a_k^2/\mu_k\quad(\mu_k>0),\qquad
 y=\sum_{\mu_k>0}(a_k/\mu_k)c_k .
\]
When $\mu_k=0$, both $Ac_k$ and $Bc_k$ vanish and we set $w_k=0$. Now
\[
 \sum_k w_k=\langle Ay,x\rangle=\langle Dy,y\rangle
             \ge\|Ay\|^2\ge\Big(\sum_k w_k\Big)^2.
\]
Thus $\sum w_k\le1$ and $\sum\mu_kw_k=\|Ax\|^2$. Apply Jensen including zero, then sum over an eigenbasis of $A$. The coefficient of $g(\mu_k)$ for $\mu_k>0$ is $\|Ac_k\|^2/\mu_k$. Adding the estimate for $B$ gives coefficient one, proving the second inequality.

For $p\ne2$, $f(u)=\epsilon_p u^{p/2}$ is strictly convex. Set $g=f$ on $[0,s^2]$ and continue by the supporting tangent at $s^2$. Then $g$ is convex, $f-g\ge0$ and $f-g$ is nondecreasing above $s^2$. Use \eqref{conv} for $g$. On the right $g$ agrees with $f$ on the spectra. On the left at least one eigenvalue of $(A+B)^2$ exceeds $t^2$. Replacing $g$ by $f$ gives \eqref{gapineq} with $d=f(t^2)-g(t^2)>0$. For $p=2$ take $g(u)=u$ and use the trace identity directly. Pass to common finite compressions by \eqref{approx}. The two upper bounds persist and the strict lower bound holds eventually.
\end{proof}

\subsection*{The trace lost in a limit}
For an ultrafilter $\U$ on $I$, write $H_\U$ for the Hilbert space of bounded families modulo $\lim_\U\|x_i\|=0$, with scalar product $\lim_\U\langle x_i,y_i\rangle$. This is complete as a quotient of $\ell_\infty(I,H)$ by a closed subspace. The quotient norm equals the limit of norms, as one sees by setting the representatives to zero outside a set in $\U$ where their norms are within $\eta$ of that limit. Let $c:H\to H_\U$ be the constant embedding. A uniformly bounded family of operators acts coordinatewise. Lifting commutes with sums, products and adjoints. We write $j^\U$ for the lift of a fixed map $j$.

\begin{lem}\label{loss}
Let $A_i$ be self-adjoint with bounded masses and lift $A$ on $H_\U$. Set
\[
         L_A=\lim_\U M(A_i),\qquad \delta_A=L_A-M(A).
\]
The symbols $L_A$ and $\delta_A$ refer to the given family and its ultrafilter. Then $\delta_A\ge0$. It vanishes for uniformly bounded ranks and for constant families. If $B_i$ is another such family with $\delta_B=0$, then
\begin{equation}\label{lossadd}
              \lim_\U M(A_i+B_i)=\delta_A+M(A+B).
\end{equation}
\end{lem}
\begin{proof}
Represent a finite test upstairs by bounded vector families. For every $\eta>0$, almost everywhere along $\U$ the norms are at most $1+\eta$ and the test bound holds with factor $(1+\eta)^2$. Otherwise unit witnesses for failure of the latter bound give a violating vector upstairs on taking their class. Divide the vectors by $1+\eta$, pass to the limit and let $\eta$ decrease to zero. This proves $M(A)\le L_A$. For ranks bounded by $k$, take eigenvector tests of length $k$, padding by zeros. Their classes give an admissible test of value $L_A$. For a constant family with value $T$ of finite mass the lift is $c_\# T$. This holds first for finite rank by a basis expansion and then by \eqref{approx} and the operator norm bound. Hence there is no loss.

Let $P_i$ be orthogonal projections of uniformly bounded ranks with lift $P$, and set $b_A(P_i)=\lim_\U M(P_i^\perp A_iP_i^\perp)$. The lift of the off-diagonal part
$A_i-P_iA_iP_i-P_i^\perp A_iP_i^\perp$ is the corresponding part of $A$. The off-diagonal rank at each coordinate is at most twice the rank of $P_i$. The finite rank case and \eqref{orth} therefore give
\begin{equation}\label{split}
 \left|L_A^{1/p}-(M(PAP)+b_A(P_i))^{1/p}\right|
                         \le 2N(A-PAP).
\end{equation}
Indeed the right side bounds the norm of the off-diagonal part upstairs by subtracting the bottom compression from $A-PAP$.

Any finite-dimensional subspace upstairs lies in the range of such a $P$. Take coordinate projections onto the spans of representatives of a basis. For each integer $n\ge1$ choose these projections so that \eqref{approx} makes $N(A-PAP)$ and $N(B-PBP)$ at most $1/n$. The rank bound may depend on $n$. By \eqref{split} the three bottom masses converge as $n\to\infty$ to $\delta_A,\delta_B,\delta_{A+B}$ respectively. Since
\[
    |b_{A+B}(P_i)^{1/p}-b_A(P_i)^{1/p}|\le b_B(P_i)^{1/p},
\]
we obtain $\delta_{A+B}=\delta_A$ if $\delta_B=0$.
\end{proof}

Consequently, for an isometric embedding $j:H\to K$, a fixed self-adjoint $T$ of finite mass on $K$, and the constant embedding $c_K:K\to K_\U$,
\begin{equation}\label{translate}
  \lim_\U M(T+j_\#A_i)=\delta_A+
          M((c_K)_\#T+(j^\U)_\#A).
\end{equation}
Indeed, pushing by $j$ leaves both masses in the definition of $\delta_A$ unchanged.

\begin{lem}\label{stable}
The norm in Theorem~\ref{sch} is stable. For bounded sequences $(x_i),(y_j)$ the two iterated limits of $\|x_i+y_j\|$ agree whenever both exist.
\end{lem}
\begin{proof}
We first note an invariance. If maps $F,G$ into a Hilbert space and maps $F',G'$ from the same respective domains into another have the same three products $F^*F,G^*G,F^*G$, the correspondence $Fu+Gv\mapsto F'u+G'v$ extends to an isometry of the closed spans. Extend it by zero on the orthogonal complement and use the inverse on the other span. Contractivity in both directions gives equality of the masses of $F_\#A+G_\#B$ and $F'_\#A+G'_\#B$.

Write $A_i=Jx_i$, $B_j=Jy_j$, and lift them to $A,B$ along $\U,\V$, respectively. Apply \eqref{translate} first in $j$, then in $i$. With $c_\U,c_\V$ the two constant embeddings of $H$, we obtain
\begin{equation}\label{swap}
  \lim_{i\to\U}\lim_{j\to\V}M(A_i+B_j)
    =\delta_A+\delta_B+M(F_\# A+G_\# B),
\end{equation}
where $F=(c_\V)^\U$ and $G$ is the constant embedding of $H_\V$ into $(H_\V)_\U$. Both maps are isometries, and $F^*G=c_\U c_\V^*$ by taking scalar products with representatives. Reversal of the order gives the same three products with the domains kept in the order $H_\U,H_\V$. The masses agree by the preceding observation. Taking $p$th roots and choosing free ultrafilters gives the assertion.
\end{proof}

\section{Rotations and repeated pairs}\label{pairs}

\subsection*{The exponent given by stability}
We use the separation theorem \cite[Theorem~1.3, eq.~(2)]{Xi}. If a real infinite-dimensional Banach space is stable and almost transitive, there exist $1\le r<\infty$ and a single ultrafilter $q$ on its isometry group such that
\begin{equation}\label{separate}
     \lim_{g\to q}\|u+gx\|^r=\|u\|^r+\|x\|^r\qquad(u,x\in X).
\end{equation}
We write $r$ for the exponent denoted by $p$ in the cited theorem, reserving $p$ for the Schatten index. The proof of the separation theorem uses the commutative convolution of pointwise limits of translates of the norm. A minimal idempotent on the isometry group yields a family of symmetric types on which rotations act uniformly on bounded tests. Grouping nearby unit types into blocks shows that the radius of a convolution of $n$ such types depends only on $n$. Comparing powers gives $n^{1/r}$, the constant-radius alternative being excluded by stability. The formal proof of \eqref{separate} is included in the independent verification file for Theorem~\ref{sch}.

Assume for now that $X$ is infinite dimensional and $p\ne2$. Lemma~\ref{stable} supplies the stability hypothesis. We claim that $r\ne p$. Put $m=\sup_{u\in S_X}\|Ju\|_{\rm op}$. Then $0<m\le1$. If $r=p$, choose $1<a<2^{1/p}$ and $m<t<am$. Fix unit vectors $x,y$. Along $q$ both $\|x+gy\|^p$ and $\|x-gy\|^p$ tend to $2$. Whenever $\|x+gy\|>a$, almost transitivity gives $h\in G$ with
\[
           \|Jh(x+gy)\|_{\rm op}>t.
\]
Indeed, rotate the normalized sum close to a unit vector $v$ with $\|Jv\|_{\rm op}>t/a$, using $\|Ju\|_{\rm op}\le\|u\|$. Apply Lemma~\ref{gap} with $s=m$ to $A=Jhx$, $B=Jhgy$. The left side of \eqref{gapineq} tends to zero independently of the choice of $h$. This contradicts the uniform positive lower bound.

\subsection*{Removing the constant part}
Use the iterated ultrafilter $\U$ on pairs $i=(g,h)$, taking $h\to q$ first and then $g\to q$. Define
\[
 D_i x=2^{-1/r}(gx-hx),\qquad
 C_x=(J D_i x)_\U,\qquad c:H\longrightarrow H_\U .
\]
Here $C_x$ is the operator lift and $c$ the constant embedding. The operators $C_x$ depend real linearly on $x$. Applying \eqref{separate} twice gives
\begin{equation}\label{balanced}
 \lim_{i\to\U}\|u+D_i x\|^r=\|u\|^r+\|x\|^r,
                  \qquad c^* C_x c=0.
\end{equation}
The second equality follows because the two terms in each matrix coefficient have identical limits along $q$. Write $\delta_x=\|x\|^p-M(C_x)\ge0$ by Lemma~\ref{loss} and \eqref{balanced} at $u=0$.

For an isometry $j:H\to K$ and a self-adjoint operator $T$ of finite mass on $K$ with $j^*Tj=0$, put
\[
 R_j(T)=(I-jj^*)T(I-jj^*),\qquad O_j(T)=T-R_j(T).
\]
Thus $R_j(T)$ acts on the orthogonal complement of $jH$ and $O_j(T)$ is the off-diagonal part. For a finite list $x_1,\ldots,x_k$ in $X$ let
\begin{equation}\label{list}
 \begin{aligned}
 s&=\sum_l\|x_l\|^r, &
 b&=\sum_l\big(\delta_{x_l}+M(R_c(C_{x_l}))\big),\\
 \phi(v)&=\sum_l\|C_{x_l}cv\|^2 && (v\in H).
 \end{aligned}
\end{equation}

\begin{lem}\label{append}
For every such list there are a real Hilbert space $K$, an isometry $j:H\to K$, a self-adjoint $T$ of finite mass and $d\ge0$ such that $j^*Tj=0$ and
\begin{align}
 d+M(T+j_\#Ju)&=(s+\|u\|^r)^{p/r} &&(u\in X), \label{law}\\
 d+M(R_j(T))&=b,\qquad \|Tjv\|^2=\phi(v) &&(v\in H). \label{tail}
\end{align}
\end{lem}
\begin{proof}
For the empty list take $K=H$, $j=I$, $T=0$, $d=0$. Given a representation, append $x$. In $K_\U$ use the embeddings
\[
 F=c_K,\quad L=j^\U,\quad j'=Fj=Lc,\quad F^*L=jc^*.
\]
The product identity follows by testing on constant vectors. Set
\[
                 T'=F_\#T+L_\# C_x,\qquad d'=d+\delta_x.
\]
Replace $u$ by $u+D_i x$ in \eqref{law}. Taking the limit with \eqref{translate} for the fixed operator $T+j_\# Ju$ and using \eqref{balanced} proves the new \eqref{law}. We have $(j')^*T'j'=0$ and $T'j'v=FTjv+LC_xcv$. The two terms are orthogonal by $F^*L=jc^*$ and $c^*C_x c=0$. Moreover,
\[
 R_{j'}(T')=F_\# R_j(T)+L_\# R_c(C_x).
\]
The summands are supported on the mutually orthogonal spaces $F(K\ominus jH)$ and $L(H_\U\ominus cH)$. Apply \eqref{orth} to get both identities in \eqref{tail} for the extended list.
\end{proof}

\subsection*{Comparison of the two growth rates}
For any representation in Lemma~\ref{append} write $W=Tj$. Then $j^*W=0$ and
\begin{equation}\label{off}
           O_j(T)=Wj^*+jW^*.
\end{equation}
The mass of this operator depends only on $\phi$. Indeed, $\phi(v)=\|Wv\|^2$ determines $W^*W$ by polarization. The isometry between closed spans used in Lemma~\ref{stable} carries one pair $(j,W)$ to any other with the same products. Conjugation by this isometry carries \eqref{off} to its counterpart, and both operators vanish off the respective spans. Consequently multiplying $\phi$ by $\lambda>0$ multiplies the mass in \eqref{off} by $\lambda^{p/2}$, as is seen by replacing $W$ by $\sqrt\lambda W$.

Fix a pair $x,y$ and denote by $s,b,\phi$ the quantities in \eqref{list} and by $m_0$ the mass in \eqref{off}. Represent $n$ repetitions of the pair by $j_n,T_n,d_n$ and write $R_n,O_n$ for the two parts. With $\alpha=p/r$ we get
\begin{equation}\label{growth}
 d_n+M(T_n)=(ns)^\alpha,\quad
 d_n+M(R_n)=nb,\quad
 M(O_n)=n^{p/2}m_0 .
\end{equation}
In particular $0\le w_n=n^{1-\alpha}b\le s^\alpha$, since compression decreases mass. As $r\ne p$, the exponent $1-\alpha$ is nonzero. If it is positive, boundedness forces $b=0$. If it is negative, $w_n\to0$ directly. Thus in both cases $w_n\to0$. Setting $a_n=M(T_n)/n^\alpha$ and $z_n=n^{p/2-\alpha}m_0$ gives
\begin{equation}\label{compare}
 s^\alpha-w_n\le a_n\le s^\alpha,\qquad
       |a_n^{1/p}-z_n^{1/p}|\le w_n^{1/p}.
\end{equation}
The second estimate is the reverse triangle inequality for $T_n-O_n=R_n$. Hence $z_n\to s^\alpha$. Taking any pair with $s>0$ forces $p/2=\alpha$, so $r=2$. For every pair, including the zero pair, we now have
\begin{equation}\label{pairmass}
                  m_0=(\|x\|^2+\|y\|^2)^{p/2}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{sch}]
For the pair $x+y,x-y$ the function $\phi$ is twice that of $x,y$, by linearity of $C$ and the parallelogram identity in $H_\U$. Equations \eqref{off} and \eqref{pairmass} give \eqref{para} on taking the power $2/p$. This settles the infinite-dimensional case for $p\ne2$. Lemma~\ref{gap} gives \eqref{para} for $p=2$.

For completeness let $0<\dim X<\infty$. Consider positive semidefinite quadratic forms $q_0$ bounded above by one on $S_X$ and let $a$ be the supremum of their minima there. Each is $2$-Lipschitz on the sphere by Cauchy--Schwarz for its bilinear form. Fix $\eta>0$ and an $\eta/8$-net on the sphere of cardinality $k$. If a form with minimum $b_0$ takes a value at least $b_0+\eta$, choose one rotation per net point carrying it within $\eta/8$ of that high point. Every unit vector lies within $\eta/8$ of a net point. For its rotation the value is at least $b_0+\eta/2$, and the other values are at least $b_0$. The average of the $k$ rotated forms has minimum at least $b_0+\eta/(2k)$. Applying this to the square of a norm-one functional, or using its already positive minimum, gives $a>0$. The same improvement shows that forms whose minima tend to $a$ converge uniformly on the sphere to $a$. By homogeneity they converge pointwise to $a\|\cdot\|^2$. Passing the parallelogram identity to the limit proves \eqref{para}. The zero space is immediate.
\end{proof}

\section{Local equations for spectral graphs}\label{spectral}

We turn to Theorem~\ref{sca}. We may work in a unital scattered algebra. Indeed, in a nonzero quotient of the unitization the image of the original algebra is either zero, leaving the scalars, or a nonzero closed ideal. A projection minimal in this ideal is minimal in the quotient since its entire corner belongs to the ideal. The inclusion into the unitization preserves positivity and norm.

Let $B$ be a unital $C^*$-algebra. Call $r\in B$ a rank-one element if $r\ne0$ and $rBr\subset\C r$. Write $rbr=\varphi_r(b)r$. The functional is linear and bounded since $|\varphi_r(b)|\le\|r\|\|b\|$. Finite sums of these elements, including the empty sum, form a two-sided $*$-ideal $J(B)$. Indeed $arb$ is zero or rank one, as seen by inserting an arbitrary element between two copies of $arb$, and the adjoint preserves the condition. A minimal projection belongs to $J(B)$.

\begin{lem}\label{correct}
Let $B$ be a unital scattered $C^*$-algebra and $S$ a nonempty family of noninvertible elements each of which is a norm limit of invertibles. There is a nonzero quotient $\pi:B\to D$ in which all elements of $\pi(S)$ are noninvertible, and for some $x\in S$ and $k\in J(D)$ the element $\pi(x)+k$ is invertible.
\end{lem}
\begin{proof}
Choose a maximal closed two-sided $*$-ideal $I$ subject to
\begin{equation}\label{preserve}
    xb+i\ \text{is noninvertible for all }x\in S,\ b\in B,\ i\in I.
\end{equation}
The zero ideal works. If $xb$ were invertible, a nearby invertible $c$ would have $cb$ invertible, forcing $b$ and then $x$ to be invertible. The closure of the union of a nonempty chain satisfies \eqref{preserve} by openness of the invertibles. Zorn's lemma applies, and $1\notin I$. Take $D=B/I$. An inverse of $\pi(x)$ would lift to a $b$ with $1-xb\in I$, contradicting \eqref{preserve}.

As $D$ has a minimal projection, $\pi^{-1}(\cl{J(D)})$ strictly contains $I$. By maximality, \eqref{preserve} fails for this larger ideal. Take the image of the resulting invertible element in $D$ and approximate its correction in $\cl{J(D)}$ by a finite sum. Openness gives $a=\pi(x)$, $b\in D$, $r\in J(D)$ with $ab+r$ invertible. Choose an invertible $c$ near $a$ with $cb+r$ invertible. Then $w=b+c^{-1}r$ is invertible and
\[
           \big(a+(1-ac^{-1})rw^{-1}\big)w=ab+r .
\]
This gives the required correction.
\end{proof}

\begin{lem}\label{fraction}
Let $F$ be holomorphic on an open set $V\subset\C^m$ with values in a unital $C^*$-algebra $D$, and let $F(s)$ be invertible at $s\in V$. Suppose some $k\in J(D)$ has a neighborhood of corrections $k'$ such that $F(z)+k'$ is invertible for every $z\in V$. Then there are holomorphic functions $d:V\to\C$, $b:V\to D$ with
\begin{equation}\label{frac}
         d(s)\ne0,\qquad F b=bF=d\,1 .
\end{equation}
\end{lem}
\begin{proof}
Induct on the number of rank-one summands of $k$. For zero summands take $d=1$, $b=F^{-1}$. Write $k=r_0+k_1$. For $t$ arbitrarily close to one, nonzero, we may arrange that $F(s)+tr_0$ is invertible. In fact $v=F(s)^{-1}r_0$ satisfies $v^2=\gamma v$ for some scalar $\gamma$, so $1+tv$ has inverse $1-tv/(1+t\gamma)$ except possibly at one $t$. Choose such a $t$ close enough that $F+r$, $r=tr_0$, admits all corrections near $k_1$.

By induction put $a=F+r$ and take $ab=ba=d\,1$, $d(s)\ne0$. Let $c=\varphi_r(b)$. Direct multiplication using $rbr=cr$ gives
\begin{equation}\label{remove}
 (a-r)\big((d-c)b+brb\big)
   =\big((d-c)b+brb\big)(a-r)=d(d-c)\,1 .
\end{equation}
At $s$, the identity $(a-r)br=(d-c)r$ shows that $d(s)-c(s)\ne0$, since $F(s)$ and $b(s)$ are invertible. The new numerator and denominator therefore satisfy \eqref{frac}.
\end{proof}

\begin{prop}\label{localzero}
Let $f$ be holomorphic on an open subset of $\C^m$ with values in a unital scattered $C^*$-algebra. Let $S$ be any nonempty set of points where $f$ is noninvertible but which are limits of points at which $f$ is invertible. There is an open polydisc $V$ centered at a point of $S$ and a holomorphic scalar function $d$ on $V$, not identically zero, vanishing on $S\cap V$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{correct} to $f(S)$. In the quotient, $F=\pi f$ is noninvertible throughout $S$ and a correction $k$ makes it invertible at one point of $S$. Joint continuity gives a polydisc about that point and a neighborhood of $k$ as in Lemma~\ref{fraction}. Choose $s$ in the polydisc where $f(s)$ is invertible. Then $F(s)$ is invertible and \eqref{frac} gives the required $d$, since $d(z)\ne0$ would make $F(z)$ invertible.
\end{proof}

\begin{lem}\label{dicho}
For a holomorphic function into a unital scattered $C^*$-algebra on a connected plane domain, either every value is noninvertible or every nonempty subset of the singular set has an isolated point. Here the singular set consists of parameters at which the value is noninvertible. In particular every spectrum is countable.
\end{lem}
\begin{proof}
Let $V$ be the nonempty open set of invertible values in the parameter domain. If its relative closure is proper, the relative boundary of that closure is nonempty. Every point of this boundary is singular and is approached from $V$. Proposition~\ref{localzero} and the isolated zeros theorem yield an isolated point of the boundary. A small punctured disc around it then meets both the interior and the exterior of the closure and avoids its boundary. This contradicts connectedness of the punctured disc. Thus $V$ is dense. Apply Proposition~\ref{localzero} to any nonempty subset of the singular set and use isolated zeros again. For the spectrum use $z\mapsto z1-a$, invertible for large $|z|$. An uncountable closed subset of the plane has a nonempty perfect subset, which would violate the assertion.
\end{proof}

\begin{prop}\label{patch}
Let $a$ be an entire function with values in a unital scattered $C^*$-algebra and put
\[
       \Sigma_a=\{(z,w)\in\C^2:w\in\sigma(a(z))\}.
\]
Every nonempty subset $S\subset\Sigma_a$ has a point near which $S$ lies in a single holomorphic graph $w=h(z)$. Furthermore, if $h$ is holomorphic on a connected plane domain and its graph lies in $\Sigma_a$ over a nonempty set without isolated points, then its entire graph on that domain lies in $\Sigma_a$.
\end{prop}
\begin{proof}
For the second assertion apply Lemma~\ref{dicho} to $h(z)1-a(z)$. For the first, the function $f(z,w)=w1-a(z)$ is singular on $S$. At each fixed $z$ the spectrum is countable, so all points of $S$ are approached by invertible values. Take $d$ on a polydisc $U\times V$ as in Proposition~\ref{localzero}.

If some vertical derivative of $d$ is nonzero at some point of $S$ in the polydisc, take the least such order $k\ge1$ over all these points. Then $\partial_w^{k-1}d$ vanishes on this part of $S$ and has nonzero vertical derivative at the chosen point. The holomorphic implicit function theorem gives the graph.

Otherwise at each point $(z,w)$ of this part of $S$ the function $d(z,\cdot)$ vanishes identically on $V$ by its Taylor series. Choose $w_0\in V$ with $d(\cdot,w_0)$ nonzero somewhere in $U$. The first coordinates in question lie among isolated zeros of this function. Isolate one such coordinate, then an isolated point in the corresponding subset of the fibre by Lemma~\ref{dicho}. A constant graph suffices there.
\end{proof}

\section{The common spectral set}\label{common}

Fix linearly independent $x,y\in X$ and let $f(t)=\|x+ty\|^2$ for real $t$. In particular $f$ is continuous and strictly positive. For $g\in G$ define a holomorphic pencil by
\begin{equation}\label{pencil}
 a_g(z)=Q(gx)+z\big(Q(gx+gy)-Q(gx)-Q(gy)\big)+z^2 Q(gy).
\end{equation}
For $t\in\R$ this equals $Q(g(x+ty))$ by real bilinearity. We take the complex parameter only after forming the three coefficients. Put
\begin{equation}\label{Gamma}
        \Gamma=\bigcap_{g\in G}\Sigma_{a_g},\qquad
        \Gamma_z=\{w:(z,w)\in\Gamma\}.
\end{equation}
This set is closed by openness of the invertibles. The pencil for the identity yields a constant $B>0$ with
\begin{equation}\label{growth2}
                 |w|\le B(1+|z|)^2\qquad ((z,w)\in\Gamma).
\end{equation}
Every nonempty subset of $\Gamma$ has the local graph property of Proposition~\ref{patch}, by using the identity pencil. The continuation assertion holds by applying the same proposition to every pencil. Every nonempty subset of a fibre has an isolated point by Lemma~\ref{dicho}.

For any fixed $v\in S_X$ we have
\begin{equation}\label{ratios}
       1\in\Gamma_t/f(t)\subset \sigma(Q(v))\subset[0,1]
                        \qquad(t\in\R).
\end{equation}
Positivity puts the norm in each spectrum. If $w\in\Gamma_t$, then $w/f(t)$ lies in the spectrum of $Q(g(x+ty)/\|x+ty\|)$ for every $g$. Rotate the unit vector towards $v$ and use continuity of $Q$ and closedness of the spectral graph. The set on the right of the first inclusion is countable by Lemma~\ref{dicho}.

\subsection*{Maximal branches}
A branch will mean a holomorphic function $h$ on a nonempty connected open set $U\subset\C$ with graph in $\Gamma$, satisfying
\begin{equation}\label{maximal}
  \big[(z,\lambda h(z))\in\Gamma\ \text{for all }z\in U\big]
                          \ \Longrightarrow\ |\lambda|\le1.
\end{equation}
By continuation the same condition holds on restriction to any smaller domain. In particular a branch cannot vanish identically.

There is a branch on a disc meeting the real axis. Apply Proposition~\ref{patch} to $\{(t,f(t)):t\in\R\}$, which lies in the graph of the identity pencil. By continuity the resulting $h$ agrees with $f$ on a real interval. Its graph belongs to $\Gamma$ on a disc by continuation, and \eqref{ratios} gives \eqref{maximal}. Conversely, every branch agrees with $f$ wherever its domain meets the real axis. On a real interval there the continuous function $h(t)/f(t)$ takes values in a fixed countable set, so is constant. Zero would imply identical vanishing. A constant strictly between zero and one would allow enlargement to $f$ on the interval and hence enlargement on the whole domain by continuation.

Let $E$ be the closure of the union of all branch graphs. It is contained in $\Gamma$. We use the following observation repeatedly.
\begin{lem}\label{fill}
If near a point $(z_0,w_0)\in E$ the set $E$ lies in a holomorphic graph $w=h(z)$, then $h$ is a branch on a disc about $z_0$. In particular that graph lies in $E$ on the disc.
\end{lem}
\begin{proof}
Choose a disc of holomorphy about $z_0$ and a neighborhood of the point projecting into it where the inclusion holds. A branch graph meets this neighborhood. By continuity on a smaller open set this branch coincides with $h$. Continuation places the graph of $h$ in $\Gamma$ throughout the disc. Any enlargement of $h$ there would enlarge the overlapping branch on its entire domain, again by continuation.
\end{proof}

\subsection*{A local maximum principle}
For compact $K\subset E$ write $\partial_E K=K\setminus\operatorname{int}_E K$. A peak is a point of $E$ at which the modulus of a locally holomorphic scalar function has a strict local maximum relative to $E$.

\begin{lem}\label{peak}
The set $E$ has no peaks. In particular, if $F$ is holomorphic near a compact $K\subset E$ and $|F|\le M$ on $\partial_E K$ for some $M\ge0$, then $|F|\le M$ throughout $K$.
\end{lem}
\begin{proof}
First suppose $|F(q)|>M$ for some $q\in K$. For sufficiently large $L>0$, any maximizer $p$ on $K$ of
\[
             L\operatorname{Re}(F(u)\overline{F(q)})+|u|_2^2
\]
satisfies $|F(p)|>M$. Indeed the first term at $q$ exceeds its upper bound on $\{|F|\le M\}$ by $L|F(q)|(|F(q)|-M)$ and the second term is bounded. Replace $|u|_2^2$ by its real affine tangent at $p$,
$2\operatorname{Re}\sum_{l=1}^2 u_l\overline{p_l}-|p|_2^2$.
This decreases the value strictly at every $u\ne p$. Exponentiating the holomorphic function whose real part is this modified expression produces a strict modulus maximum at $p$. Under the boundary bound $p$ is in the relative interior of $K$ and is a peak of $E$.

Suppose now the set of peaks is nonempty. Proposition~\ref{patch} gives a peak $p$ and a neighborhood where every peak satisfies $w=h(z)$ for a holomorphic $h$. Let $g$ witness the peak at $p$, with $|g(p)|>0$ (use a constant if $p$ is isolated). If $E$ itself lies locally in the graph, Lemma~\ref{fill} and the one-variable maximum modulus principle give a contradiction.

Otherwise take $K$ to be the intersection of $E$ with a sufficiently small closed ball about $p$ in this neighborhood. On its relative boundary $|g|\le M<|g(p)|$ for some $M\ge0$ by compactness and strictness. Choose $q\in K$ off the graph with $|g(q)|>M$. Write $D(z,w)=w-h(z)$. For large $n$,
\[
           |g(q)|^n |D(q)|>M^n\max_K |D|.
\]
Apply the first paragraph to $F=g^nD$ at this threshold. We get a peak in $K$ where $D\ne0$, contrary to the choice of neighborhood. This proves both assertions.
\end{proof}

\begin{lem}\label{transport}
The first coordinate projection $E\to\C$ is open. The sets $E_t/f(t)$, where $E_z=\{w:(z,w)\in E\}$, are independent of real $t$.
\end{lem}
\begin{proof}
Take a relatively open subset of $E$ meeting the fibre over $z_0$. Choose a point $(z_0,w_0)$ isolated in this part of the fibre. Cut $E$ by a small closed ball about the point, giving a compact $K$ contained in the open subset with only the center over $z_0$. The projection of $\partial_E K$ stays a positive distance from $z_0$, say at least $3\rho>0$. If this boundary is empty any $\rho>0$ works. If $|a-z_0|<\rho$ and $a$ is missing from the projection of $K$, the function $1/(z-a)$ on $K$ is bounded by $1/(2\rho)$ on the relative boundary but exceeds $1/\rho$ at the center. This contradicts Lemma~\ref{peak}.

Let $D$ be a closed disc whose boundary misses the countable set $\sigma(Q(v))$ in \eqref{ratios}. The set of $t\in\R$ for which $E_t/f(t)$ meets $D$ is closed by compactness of $D$ and closedness of $E$. Each hit is in the interior of $D$. Openness of the projection applied near the hit, with continuity of $f$, makes the parameter set open as well. It is therefore empty or all of $\R$. About any given ratio one can take such discs with radii tending to zero, since there are only countably many forbidden radii. Closedness of each normalized fibre proves the claim.
\end{proof}

\subsection*{From a real interval to a complex neighborhood}
\begin{lem}\label{reflection}
Suppose $t_0\in\R$ and $w_0$ is an isolated point of $E_{t_0}$. Let $h_0$ be holomorphic near $t_0$ and assume $w=h_0(t)$ on the real fibres of $E$ near $(t_0,w_0)$. Then $E$ lies in the graph of $h_0$ in a neighborhood of this point.
\end{lem}
\begin{proof}
Intersect $E$ with a small closed ball centered at $(t_0,w_0)$ in the indicated neighborhood, with only the center over $t_0$. As in Lemma~\ref{transport} the relative boundary projects away from $t_0$. Cut this compact set further by $|z-t_0|\le d$, with $d>0$ small enough to avoid that boundary. The resulting compact neighborhood $K$ in $E$ has relative boundary only over $|z-t_0|=d$.

Put $\zeta=z-t_0$. For $s=1,-1$ take the part of $K$ with $s\operatorname{Im}\zeta\ge0$. On this part apply Lemma~\ref{peak} to
\begin{equation}\label{barrier}
      (w-h_0(z))\exp\big(n(d^2+2s d\,\mathrm i\zeta-\zeta^2)\big).
\end{equation}
On the diameter the first factor vanishes. On the semicircle the real part inside the parentheses is $2|\operatorname{Im}\zeta|(|\operatorname{Im}\zeta|-d)\le0$. These two sets contain the relative boundary. Thus the modulus is bounded by $\max_K|w-h_0(z)|$ independently of $n$. Near the center the same real part is strictly positive. Letting $n\to\infty$ in both half-discs proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sca}]
Fix a branch $h$ defined near a real $t_0$ as above. In particular $h(t_0)=f(t_0)$. If $E_{t_0}$ contains another value, choose an isolated point $w_0$ of $E_{t_0}\setminus\{f(t_0)\}$. It is isolated in the whole fibre. Put $\lambda=w_0/f(t_0)$. By Lemma~\ref{transport} the real fibres near $(t_0,w_0)$ lie in the graph of $\lambda h$. Indeed, $w f(t_0)/f(t)$ belongs to $E_{t_0}$ and remains close to $w_0$, so must equal $w_0$. Lemmas~\ref{reflection} and~\ref{fill} show that $\lambda h$ is a branch near $t_0$. Its real value at $t_0$ must be $f(t_0)$, a contradiction.

It follows from Lemma~\ref{transport} that $E_t=\{f(t)\}$ for every real $t$. Apply Lemma~\ref{reflection} once more at $(t_0,f(t_0))$ with $h_0=h$. In fact all of $E$ over a sufficiently small disc about $t_0$ lies on this graph. Otherwise a sequence outside the graph with $z\to t_0$ would have a convergent subsequence by \eqref{growth2}, and its limit would be the unique point of $E$ over $t_0$ by closedness. This violates the local inclusion.

Let $P$ be the Taylor polynomial of $h$ at $t_0$ of degree at most two. On $E$ with $z\ne t_0$ consider
\begin{equation}\label{annulus}
                     \frac{(w-P(z))^2}{(z-t_0)^5}.
\end{equation}
Its modulus tends uniformly to zero as $z\to t_0$ by the cubic Taylor remainder and as $|z|\to\infty$ by \eqref{growth2}. The part of $E$ over a closed annulus about $t_0$ is compact and its relative boundary projects to the two circles. Lemma~\ref{peak}, with the radii tending to zero and infinity, forces \eqref{annulus} to vanish. In particular $f(t)=P(t)$ on $\R$.

The constant term in powers of $t$ is $\|x\|^2$ and the coefficient of $t^2$ is $\lim_{t\to\infty}f(t)/t^2=\|y\|^2$. Adding the values at $1$ and $-1$ gives \eqref{para}. For linearly dependent vectors this identity follows directly by homogeneity. This finishes the proof.
\end{proof}

\section*{AI assistance and formal verification}
\begingroup\small\raggedright\setlength{\parskip}{3pt}
The author chose the research direction and requested a review and formal verification. OpenAI Codex developed the proofs, searched for related work, wrote the manuscript and Lean files, and ran the checks.

In \texttt{SchattenTrace.lean}, the real and complex cases of Theorem~\ref{sch} are \texttt{Sch.\allowbreak schatten\_\allowbreak real\_trace} and \texttt{Sch.\allowbreak schatten\_\allowbreak complex\_trace}. The trace sums the $p/2$ powers of the nonzero eigenvalues of $A^*A$ with multiplicities. This file includes \texttt{Rig.separation}, the formal proof of \cite[Theorem~1.3]{Xi}.

In \texttt{ScatteredRigidity.lean}, Theorem~\ref{sca} and the subspace assertion of Corollary~\ref{sub} correspond to \texttt{Scatter.\allowbreak scattered\_\allowbreak quadratic} and \texttt{Scatter.\allowbreak scattered\_\allowbreak subspace}. Scatteredness is imposed on the unitization in the nonunital formulation. The formal conclusions give an inner product inducing the original norm.

Both files were compiled with Lean 4.33.1 and Mathlib and replayed with \texttt{leanchecker}. The main declarations use only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\par\endgroup


\begin{thebibliography}{99}
\bibitem{Ar}
J. Arazy,
\href{https://doi.org/10.2307/2043710}{\emph{On stability of unitary matrix spaces}},
Proc. Amer. Math. Soc. \textbf{87} (1983), 317--321.

\bibitem{Ba}
F. Baudier,
\href{https://doi.org/10.1007/s13398-021-01179-0}{\emph{Barycentric gluing and geometry of stable metrics}},
Rev. R. Acad. Cienc. Exactas F\'is. Nat. Ser. A Mat. RACSAM \textbf{116} (2022), Paper No. 37.

\bibitem{CFR}
F. Cabello S\'anchez, V. Ferenczi and B. Randrianantoanina,
\href{https://doi.org/10.1007/s40863-021-00234-3}{\emph{On Mazur rotations problem and its multidimensional versions}},
S\~ao Paulo J. Math. Sci. \textbf{16} (2022), 406--458.

\bibitem{DR}
S. J. Dilworth and B. Randrianantoanina,
\href{https://arxiv.org/abs/1310.7139}{\emph{On an isomorphic Banach--Mazur rotation problem and maximal norms in Banach spaces}},
arXiv:1310.7139.

\bibitem{GK}
S. Ghasemi and P. Koszmider,
\href{https://arxiv.org/abs/1611.00221}{\emph{Noncommutative Cantor--Bendixson derivatives and scattered $C^*$-algebras}},
arXiv:1611.00221.

\bibitem{KM}
J.-L. Krivine and B. Maurey,
\emph{Espaces de Banach stables},
Israel J. Math. \textbf{39} (1981), 273--295.

\bibitem{Mc}
C. A. McCarthy,
\emph{$c_p$},
Israel J. Math. \textbf{5} (1967), 249--271.

\bibitem{RX}
Y. Raynaud and Q. Xu,
\href{https://doi.org/10.1016/S0022-1236(03)00045-4}{\emph{On subspaces of non-commutative $L_p$-spaces}},
J. Funct. Anal. \textbf{203} (2003), 149--196.
\href{https://arxiv.org/abs/math/0307169}{arXiv:math/0307169}.

\bibitem{Sl}
Z. S{\l}odkowski,
\href{https://doi.org/10.1007/BF01679703}{\emph{Analytic set-valued functions and spectra}},
Math. Ann. \textbf{256} (1981), 363--386.

\bibitem{Xi}
Z. Xiang, \href{https://hexagonmath.org/2612.06515v1}{\emph{Contractions on stable almost transitive Banach spaces}},
Hexagon 2612.06515v1 (2026).
\end{thebibliography}
\end{document}